\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,top=1in,bottom=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage[lining]{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{booktabs}
\hypersetup{
  pdftitle={The sharp threshold in Jonasson's conjecture on Gaussian zero-sum games},
  pdfauthor={Yunpeng Li},
  pdfsubject={Full-support equilibria in Gaussian zero-sum games},
  pdfkeywords={zero-sum games, Gaussian random matrices, full-support equilibria, equalizing strategies, Jonasson's conjecture}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\trans}{^{\mathsf T}}
\title{\vspace{-2.1em}\bfseries The sharp threshold in Jonasson's conjecture\\
on Gaussian zero-sum games}
\author{Yunpeng Li}
\date{\vspace{-1.6em}}
\begin{document}
\maketitle

\begin{abstract}
Let $M$ be a $k\times k$ matrix with independent standard Gaussian
entries. Let $R_k$ be $4^{k-1}$ times the probability that the zero-sum
game with payoff matrix $M$ has an equilibrium in which both players
assign positive probability to every action. Jonasson conjectured that $1\le R_k\le2$.
We prove the lower bound in every dimension and show that the upper
bound holds exactly for $k\le5$. We derive an integral for the
probability of full support from the joint density of the two vectors
that solve the indifference equations without sign constraints.
Expanding this integral gives a series of squared moments for $R_k$.
Its first term exceeds two for every $k\ge6$.
Four further moments and a bound on the remainder give
$1.9984<R_5<1.9996$. We also obtain $R_k\sim\sqrt{\pi k/(2(\pi-1))}$.
\end{abstract}

\section{Jonasson's conjecture}
Let $M$ be a $k\times k$ matrix of independent $N(0,1)$ entries.
The row player maximizes the payoff $p\trans Mq$ and the column
player minimizes it. Each player chooses a vector in the probability
simplex
\[
 \Delta_{k-1}=\{p\in[0,\infty)^k:\one\trans p=1\},
\]
where $\one$ is the vector of ones. A strategy uses every action
with positive probability exactly when it belongs to the relative interior
\[
 \Delta_{k-1}^{\circ}=\{p\in(0,\infty)^k:\one\trans p=1\}.
\]
Define the event
\begin{equation}\label{eq:event}
 E_k=\bigl\{\exists\,(p,q,v)\in(\Delta_{k-1}^{\circ})^2\times\R
            \ \text{such that}\ Mq=M\trans p=v\one\bigr\}.
\end{equation}
Section~\ref{sec:direct} shows that $E_k$ is precisely the event that
the game has a full-support equilibrium. Each vector makes the
opponent indifferent among all pure actions. We study the ratio
\begin{equation}\label{eq:R}
 R_k=4^{k-1}\Prob(E_k).
\end{equation}
The normalization has a probabilistic meaning. If we allow signed
coordinates summing to one, the equations in~\eqref{eq:event} almost
surely have a unique solution. Each of $p$ and $q$ is positive with
probability $2^{1-k}$. Thus $R_k$ compares the probability of simultaneous
positivity with the product $(2^{1-k})^2$ of the marginal probabilities.
Jonasson \cite[Conjecture~2.5]{jonasson} conjectured that $1\le R_k\le2$
for all $k$.

\begin{theorem}\label{thm:main}
For every positive integer $k$,
\begin{equation}\label{eq:lower}
 R_k\ge L_k:=\frac{2\,\Gamma(1+k/2)}{\sqrt\pi\,\Gamma((k+1)/2)}
 \ge 1 .
\end{equation}
We have $R_k<2$ for $1\le k\le5$ and $R_k>2$ for every $k\ge6$.
In particular,
\[
 1.9984<R_5<1.9996<2<\frac{32}{5\pi}\le R_6 .
\]
\end{theorem}

\paragraph{Proof strategy.}
Section~\ref{sec:direct} derives the integral~\eqref{eq:exact} for $\Prob(E_k)$ from
the joint density of the signed vectors. Section~\ref{sec:finite}
proves $R_k\ge L_k\ge1$ for all $k$, shows that $L_k>2$ for $k\ge6$,
and bounds the series remainder to prove $R_k<2$ for $2\le k\le5$.

\clearpage
\section{Computing the probability of simultaneous positivity}\label{sec:direct}
The case $k=1$ gives $R_1=L_1=1$. Throughout this section $k\ge2$.

\subsection{Equilibrium and the indifference equations}
A pair $p,q\in\Delta_{k-1}$ is an equilibrium if and only if
\[
 (p')\trans Mq\le p\trans Mq\le p\trans Mq'
 \quad\text{for every }p',q'\in\Delta_{k-1}.
\]
At equilibrium let $v=p\trans Mq$. Considering pure strategies gives
$Mq\le v\one$ and $M\trans p\ge v\one$ coordinatewise. Moreover,
\begin{align*}
 \sum_{i=1}^k p_i\big(v-(Mq)_i\big)&=0,\\
 \sum_{j=1}^k q_j\big((M\trans p)_j-v\big)&=0 .
\end{align*}
All summands are nonnegative. For $p,q\in\Delta_{k-1}^{\circ}$ every
difference must vanish. Conversely, the equalities in~\eqref{eq:event}
imply that neither player can change the payoff by deviating. This proves the equivalence.

\subsection{Solving without sign constraints}\label{sec:solve}
Let $e=\one/\sqrt k$ and let the columns of $U$ form an orthonormal
basis of $e^\perp$. For $\one\trans p=\one\trans q=1$ there are unique $x,y\in\R^{k-1}$ such that
\begin{align*}
 p&=(e+Ux)/\sqrt k,\\
 q&=(e+Uy)/\sqrt k.
\end{align*}
Write the matrix in this basis as
\[
 (e,U)\trans M(e,U)=\begin{pmatrix}\alpha&g\trans\\h&D\end{pmatrix}.
\]
By orthogonal invariance the entries remain independent standard normals.
The block $D$ is square of order $k-1$ and is invertible almost surely,
since each column almost surely avoids the span of the preceding columns.
In~\eqref{eq:event} the components perpendicular to $e$ must vanish, so
\begin{align*}
 \sqrt k\,U\trans M\trans p&=g+D\trans x=0,\\
 \sqrt k\,U\trans Mq&=h+Dy=0 .
\end{align*}
Solving these equations yields
\begin{equation}\label{eq:solve}
 \begin{aligned}
 x&=-(D\trans)^{-1}g,\\
 y&=-D^{-1}h.
 \end{aligned}
\end{equation}
The components along $e$ agree since
\[
 kv=\alpha+h\trans x=\alpha+g\trans y=\alpha-x\trans Dy .
\]
For invertible $D$, the event $E_k$ therefore occurs exactly when
$e+Ux>0$ and $e+Uy>0$ coordinatewise, with $x,y$ as in~\eqref{eq:solve}.
On $E_k$ the game value is $v$. Any optimal row strategy earns at least
$v$ against each column and exactly $v$ against $q>0$. It must
equalize all columns, so~\eqref{eq:solve} fixes $p$. Likewise $q$ is unique.

\subsection{The marginal law of each vector}\label{sec:single}
The kernel of $[\,g\ D\trans\,]$ is the line spanned by $(1,x\trans)\trans$.
Right multiplication by any orthogonal matrix preserves the Gaussian
law, so this is a uniform random line. In the original coordinates,
$p$ is its intersection with the hyperplane $\one\trans p=1$.
For a standard Gaussian vector $N\in\R^k$ we therefore have
\[
 p\ \stackrel{\mathrm{law}}{=}\ \frac{N}{\one\trans N}.
\]
This ratio is positive exactly when all $k$ entries of $N$ have the same sign, an
event of probability $2^{1-k}$. Since $G=(|N_1|,\ldots,|N_k|)\trans$
is independent of the signs, the conditional law of $p$ given $p>0$ is the law of
\begin{equation}\label{eq:draw}
 \frac{G}{\one\trans G}.
\end{equation}
See also \cite[pp.~137--138]{jonasson} and \cite[p.~9]{bergroth}.
Transposing $M$ gives the same law for $q$.
Almost surely, neither vector has a zero coordinate. Thus allowing
nonnegative strategies in~\eqref{eq:event}, as in Jonasson's
equalizing condition \cite[p.~134]{jonasson}, gives the same probability.

In the basis $(e,U)$ the same random line represents $x$ as a vector
of $k-1$ independent standard normals divided by another independent
standard normal. Conditioning on the denominator gives the density
\begin{equation}\label{eq:marginal}
 f_x(x)=\int_{\R} \frac{|t|^{k-1}e^{-(1+\|x\|^2)t^2/2}}{(2\pi)^{k/2}}\,dt
 =\frac{\Gamma(k/2)}{\pi^{k/2}(1+\|x\|^2)^{k/2}} .
\end{equation}
The density $f_y$ has the same form.

For $k=2$, take $U=(1,-1)\trans/\sqrt2$. Then $p>0$ means $|x|<1$,
and $q>0$ means $|y|<1$. For $D\ne0$,~\eqref{eq:solve} shows that $E_2$ occurs exactly when
$|D|>\max\{|g|,|h|\}$. By symmetry $\Prob(E_2)=1/3$, as in
\cite[p.~136]{jonasson}.

\subsection{The joint density}\label{sec:joint}
The dependence in~\eqref{eq:solve} comes from the shared matrix $D$.
Conditional on $D$, the vectors $x$ and $y$ are independent.
The map $(x,y)\mapsto(-D\trans x,-Dy)$ has absolute Jacobian
$(\det D)^2$. Averaging the conditional density gives
\begin{equation}\label{eq:before}
 f_{x,y}(x,y)=\frac1{(2\pi)^{k-1}}
 \E_D\!\left[(\det D)^2 e^{-(\|D\trans x\|^2+\|Dy\|^2)/2}\right].
\end{equation}

\paragraph{Reducing the matrix integral to one entry.}
For fixed $x,y$, choose orthonormal bases in the range and domain of $D$
so that $x=\|x\|e_1$ and $y=\|y\|e_1$, where $e_1$ is the first coordinate
vector. These changes preserve the Gaussian law and $(\det D)^2$. Thus
\begin{align*}
 \|D\trans x\|^2&=\|x\|^2\sum_j D_{1j}^2,\\
 \|Dy\|^2&=\|y\|^2\sum_i D_{i1}^2 .
\end{align*}
For any vector $p$ with coordinate sum one, the cosine of its angle
with the uniform strategy is
\begin{equation}\label{eq:cosine}
 c(p)=\frac{e\trans p}{\|p\|}=\frac{1}{\sqrt k\,\|p\|}.
\end{equation}
Since $k\|p\|^2=1+\|x\|^2$ and $k\|q\|^2=1+\|y\|^2$, including the
density of $D$ in~\eqref{eq:before} gives coefficients $c(p)^{-2}$
and $c(q)^{-2}$ for the squares of the first-row and first-column
entries, respectively, except at their intersection. There the
coefficient is
\[
 1+\|x\|^2+\|y\|^2=\frac{1-(1-c(p)^2)(1-c(q)^2)}{c(p)^2c(q)^2}.
\]

Write $D$ in terms of a matrix $B$ by multiplying the first row of
$B$ by $c(p)$ and the first column by $c(q)$. The Jacobian is
$[c(p)c(q)]^{k-1}$ and $\det D=c(p)c(q)\det B$. The sum of squares
in the exponent becomes
\[
 \sum_{i,j}B_{ij}^2-(1-c(p)^2)(1-c(q)^2)B_{11}^2 .
\]
Thus, if $B$ has independent standard normal entries,
\begin{equation}\label{eq:rescale}
 f_{x,y}(x,y)=\frac{[c(p)c(q)]^{k+1}}{(2\pi)^{k-1}}\,
 \E_B\!\left[(\det B)^2 e^{(1-c(p)^2)(1-c(q)^2)B_{11}^2/2}\right].
\end{equation}

\paragraph{Averaging the squared determinant.}
Fix $B_{11}=w$. Two distinct permutations in the determinant expansion
differ in at least two rows, hence in some row other than the first.
A centered entry in that row occurs just once, so the cross term has
mean zero. Of the $(k-1)!$ matching pairs, $(k-2)!$ use $B_{11}$
and contribute $w^2$ each. Each other pair contributes one. Hence
\begin{equation}\label{eq:det}
 \E[(\det B)^2\mid B_{11}=w]
 =(k-1)!\left(1+\frac{w^2-1}{k-1}\right).
\end{equation}
For $0\le t<1$ the remaining Gaussian integral is
\begin{equation}\label{eq:H}
 H_k(t)=\int_{\R}\left(1+\frac{w^2-1}{k-1}\right)
 \frac{e^{-(1-t)w^2/2}}{\sqrt{2\pi}}\,dw .
\end{equation}
Substituting $u=\sqrt{1-t}\,w$ shows that the integrals of $1$ and $w^2$
against the Gaussian factor are $(1-t)^{-1/2}$ and $(1-t)^{-3/2}$.
It follows that
\begin{equation}\label{eq:Hform}
 H_k(t)=\frac1{\sqrt{1-t}}+\frac{t}{(k-1)(1-t)^{3/2}} .
\end{equation}

\subsection{An exact integral for \texorpdfstring{$\Prob(E_k)$}{the probability of full support}}\label{sec:restrict}
Substitution of~\eqref{eq:det} into~\eqref{eq:rescale} gives
\[
 f_{x,y}(x,y)=\frac{(k-1)!}{(2\pi)^{k-1}}[c(p)c(q)]^{k+1}
 H_k\bigl((1-c(p)^2)(1-c(q)^2)\bigr).
\]
Divide by the product of the marginal densities in~\eqref{eq:marginal}.
Since $(1+\|x\|^2)^{-k/2}=c(p)^k$, only one power of $c(p)$ remains.
The same holds for $c(q)$. The constant simplifies to
\[
 \frac{\pi(k-1)!}{2^{k-1}\Gamma(k/2)^2}
 =\frac{\sqrt\pi\,\Gamma((k+1)/2)}{\Gamma(k/2)}=\frac{k}{L_k}.
\]
The first equality follows from the gamma duplication formula, or
by checking $k=1,2$ and using $\Gamma(u+1)=u\Gamma(u)$ to increase
$k$ by two. Thus
\begin{equation}\label{eq:pair}
 \frac{f_{x,y}(x,y)}{f_x(x)f_y(y)}
 =\frac{k}{L_k}c(p)c(q)H_k\bigl((1-c(p)^2)(1-c(q)^2)\bigr).
\end{equation}

\clearpage
\paragraph{Restricting to positive strategies.}
Under the product density $f_x(x)f_y(y)$ the induced vectors $p,q$
are independent. The event $p>0,\ q>0$ has probability $4^{1-k}$
under this density. Given this event, their law $Q_k$ is that of two
independent draws from~\eqref{eq:draw}. Integrating the density
ratio~\eqref{eq:pair} over this event against the product density gives
\begin{equation}\label{eq:exact}
 \Prob(E_k)=\frac{k}{4^{k-1}L_k}
 \int_{(\Delta_{k-1}^{\circ})^2}
 c(p)c(q)H_k\bigl((1-c(p)^2)(1-c(q)^2)\bigr)\,dQ_k(p,q).
\end{equation}

Atashbar's counting formula \cite[\S5.2, eq.~(13), pp.~28--29]{atashbar}
also yields~\eqref{eq:exact}. Take payoff correlation $-1$ and
support size $k$ for both players in a $k\times k$ game.
By uniqueness, the number of full-support equilibria is then
$\mathbf 1_{E_k}$ almost surely, so its expectation is $\Prob(E_k)$.

\section{Proof of the dimension-six threshold}\label{sec:finite}
To prove Theorem~\ref{thm:main}, we first show that $R_k\ge L_k\ge1$
for all $k$. We then prove that $R_k>2$ exactly when $k\ge6$.
Since $R_1=L_1=1$, take $k\ge2$ below. Expectations over $p,q$ refer to $Q_k$.

\subsection{The lower bound and the cases \texorpdfstring{$k\ge6$}{k at least 6}}\label{sec:lower}
Since $H_k(t)\ge1$ by~\eqref{eq:Hform}, independence in~\eqref{eq:exact} gives
\begin{equation}\label{eq:lowerstart}
 R_k\ge\frac{k}{L_k}\E[c(p)c(q)]=\frac{k}{L_k}(\E c(p))^2 .
\end{equation}
To evaluate this mean, let $S_j=\sum_{i=1}^jG_i$ for the independent
half-normal variables in~\eqref{eq:draw}. Their mean is
$\mu=\E G_1=\sqrt{2/\pi}$. By~\eqref{eq:cosine},
\[
 c(p)=\frac{S_k}{\sqrt k\,\|G\|}.
\]
The direction of a standard Gaussian vector is independent of its length.
Taking absolute values preserves this property. Hence $c(p)$ and
$\|G\|$ are independent. The radial density is proportional to
$r^{k-1}e^{-r^2/2}$ on $r>0$. Substituting $u=r^2/2$ in the radial
integrals gives, for $\ell\ge0$,
\begin{equation}\label{eq:chi}
 \E\|G\|^\ell=2^{\ell/2}\frac{\Gamma((k+\ell)/2)}{\Gamma(k/2)} .
\end{equation}
Taking expectations in $S_k=\sqrt k\,\|G\|c(p)$ now yields
\begin{equation}\label{eq:mean}
 \E c(p)=\frac{k\mu}{\sqrt k\,\E\|G\|}=\frac{L_k}{\sqrt k}.
\end{equation}
Thus~\eqref{eq:lowerstart} gives $R_k\ge L_k$. Applying the gamma
recurrence to~\eqref{eq:lower} yields
\[
 \frac{L_{k+2}}{L_k}=\frac{k+2}{k+1}>1 .
\]
Both parity subsequences increase. They start at $L_1=1$ and
$L_2=4/\pi>1$, so $R_k\ge1$ for all $k$. The same recurrence gives
\begin{align*}
 L_6&=\frac{32}{5\pi}>2,\\
 L_7&=\frac{35}{16}>2.
\end{align*}
It follows that $R_k>2$ for every $k\ge6$.

\subsection{A series of squared moments}
For $2\le k\le5$ we need to control the excess of $R_k$ over $L_k$.
The second term of~\eqref{eq:Hform} is $2t/(k-1)$ times the derivative
of the first. Differentiating the binomial series gives
\begin{equation}\label{eq:binomial}
 H_k(t)=\sum_{n=0}^\infty
 \left(1+\frac{2n}{k-1}\right)\frac{\binom{2n}{n}}{4^n}t^n .
\end{equation}
For $n\ge0$ define the normalized moments of a single draw by
\[
 m_n=\frac{\E[c(p)(1-c(p)^2)^n]}{\E c(p)} .
\]
In~\eqref{eq:exact} put $t=(1-c(p)^2)(1-c(q)^2)$. Independence
under $Q_k$ and~\eqref{eq:mean} give
\[
 \frac{k}{L_k^2}\E_{Q_k}\!\left[c(p)c(q)t^n\right]
 =\left(\frac{\E[c(p)(1-c(p)^2)^n]}{\E c(p)}\right)^2=m_n^2 .
\]
Since the terms in~\eqref{eq:binomial} are nonnegative, termwise integration
by monotone convergence gives
\begin{equation}\label{eq:series}
 \frac{R_k}{L_k}=\sum_{n=0}^\infty
 \left(1+\frac{2n}{k-1}\right)\frac{\binom{2n}{n}}{4^n}m_n^2 .
\end{equation}
The constant term equals one. Each further term improves the lower bound.

\paragraph{Bounding the remainder.}
Every probability vector satisfies $1/k\le\|p\|^2\le1$. Hence
\begin{equation}\label{eq:range}
 0\le (1-c(p)^2)(1-c(q)^2)\le(1-1/k)^2 .
\end{equation}
Fix $0<r<1$. For $0\le t\le r$ and $n\ge N$ we have
\[
 t^n\le t^N r^{n-N}.
\]
Since the coefficients are positive, the terms of degree at least $N$ in
$H_k(t)$ sum to at most $(t/r)^N$ times their sum at $r$.
If this tail is at most $C t^N$, its contribution to $R_k/L_k$ is at
most $C m_N^2$ by the weighted expectation above. We use $N=1$ for
dimensions two through four and $N=4$ for dimension five.

\subsection{Computing the moments}
Expanding $(1-c(p)^2)^n$ gives
\begin{equation}\label{eq:expand}
 m_n=\sum_{i=0}^n(-1)^i\binom ni\frac{\E[c(p)^{2i+1}]}{\E c(p)} .
\end{equation}
Since $S_k=\sqrt k\,\|G\|c(p)$ and $c(p)$ is independent of $\|G\|$,
the radial moments~\eqref{eq:chi} give
\begin{equation}\label{eq:odd}
 \frac{\E[c(p)^{2i+1}]}{\E c(p)}
 =\frac{\E[S_k^{2i+1}]}{\E S_k}\frac{\E\|G\|}{k^i\,\E\|G\|^{2i+1}}
 =\frac{\E[S_k^{2i+1}]}{k^{i+1}\mu\prod_{h=1}^i(k+2h-1)} .
\end{equation}

Thus $m_1,\ldots,m_4$ require only the moments of $S_k$ through degree nine.

\clearpage
\paragraph{A recurrence for the moments of the sum.}
For any polynomial $f$, integration by parts with the half-normal
density gives
\[
 \E[G_1 f(G_1)]
 =-\mu\int_0^\infty f(x)\frac{d}{dx}e^{-x^2/2}\,dx
 =\mu f(0)+\E[f'(G_1)] .
\]
By symmetry $\E[S_j^{\ell+1}]=j\,\E[G_j S_j^\ell]$.
Condition on $S_{j-1}$ and integrate by parts with $f(x)=(S_{j-1}+x)^\ell$.
The boundary term is $\mu S_{j-1}^\ell$ and the derivative at $G_j$ is
$\ell S_j^{\ell-1}$. Taking expectations gives, for $j,\ell\ge1$,
\begin{equation}\label{eq:recurrence}
 \E[S_j^{\ell+1}]
 =j\ell\,\E[S_j^{\ell-1}]+j\mu\,\E[S_{j-1}^{\ell}]
 .
\end{equation}
Start with $S_0=0$, $\E[S_j^0]=1$ and $\E S_j=j\mu$. For example,
\begin{align*}
 \E[S_k^2]&=k+k(k-1)\mu^2,\\
 \E[S_k^3]&=2k\,\E S_k+k\mu\,\E[S_{k-1}^2]
 =k\mu\big[3k-1+(k-1)(k-2)\mu^2\big].
\end{align*}
Consequently
\begin{equation}\label{eq:first}
 m_1=1-\frac{\E[c(p)^3]}{\E c(p)}
 =1-\frac{3k-1+(k-1)(k-2)\mu^2}{k(k+1)}
 =\frac{(k-1)[k-1-(k-2)\mu^2]}{k(k+1)} .
\end{equation}

\subsection{Dimensions two through four}\label{sec:small}
Polynomial division and integration give the elementary bounds
\[
 0<\frac{22}{7}-\pi=\int_0^1\frac{x^4(1-x)^4}{1+x^2}\,dx
 <\int_0^1 x^4(1-x)^4\,dx=\frac1{630}.
\]
Thus $157/50<\pi<22/7$ and $7/11<\mu^2=2/\pi<100/157$.
We use~\eqref{eq:first} to bound $m_1$ and~\eqref{eq:Hform} to evaluate
$H_k(r)$ at $r=(1-1/k)^2$.
\[
 \renewcommand{\arraystretch}{1.23}
 \begin{array}{c|ccc}
 k&2&3&4\\ \hline
 r&1/4&4/9&9/16\\
 H_k(r)&8/(3\sqrt3)&21/(5\sqrt5)&40/(7\sqrt7)\\
 \text{upper bound on }m_1 &1/6&5/22&57/220\\
 L_k&4/\pi&3/2&16/(3\pi)
 \end{array}
\]
Squaring shows $H_k(r)\le1+9r/4$ in all three columns.
With $N=1$ the remainder estimate gives, for $0\le t\le r$,
\[
 H_k(t)\le1+\frac{H_k(r)-1}{r}t\le1+\frac94t .
\]
Since $m_1<13/50$ and $L_k<17/10$,
\[
 R_k\le L_k\left(1+\frac94m_1^2\right)
 <\frac{17}{10}\left(1+\frac94\left(\frac{13}{50}\right)^2\right)
 =1.95857<2 .
\]

\clearpage
\subsection{Dimension five}\label{sec:five}
Here $L_5=15/8$, so we need $R_5/L_5-1<1/15$. The expansion~\eqref{eq:binomial} begins
\[
 H_5(t)=1+\tfrac34(t+t^2)+\tfrac{25}{32}t^3
             +\tfrac{105}{128}t^4+\cdots .
\]
Truncating after $t^4$ gives a lower bound. For the upper bound, apply the remainder estimate with $N=4$. At $r=16/25$,
\[
 H_5(r)=\frac{65}{27}<\frac{188393}{78125}
 =1+\tfrac34(r+r^2)+\tfrac{25}{32}r^3+\tfrac52r^4 .
\]
Thus the sum of the terms of degree four and higher lies between
$\tfrac{105}{128}t^4$ and $\tfrac52t^4$ for $0\le t\le16/25$.
Taking expectations as in~\eqref{eq:series} gives
\begin{equation}\label{eq:five}
 \frac{105}{128}m_4^2\le
 \frac{8R_5}{15}-1-\frac34(m_1^2+m_2^2)-\frac{25}{32}m_3^2
 \le\frac52m_4^2 .
\end{equation}

\paragraph{Computing the four moments.} Applying~\eqref{eq:recurrence} gives
\begin{align*}
 \E[S_5^3]/(5\mu)&=14+12\mu^2,\\
 \E[S_4^4]&=12\,\E[S_4^2]+4\mu\,\E[S_3^3]
 =48+240\mu^2+24\mu^4,\\
 \E[S_5^5]/(5\mu)&=20\,\E[S_5^3]/(5\mu)+\E[S_4^4]
 =328+480\mu^2+24\mu^4,\\
 \E[S_5^7]/(5\mu)&=10\,800+20\,496\mu^2+1680\mu^4,\\
 \E[S_5^9]/(5\mu)&=458\,880+1\,015\,296\mu^2+104\,832\mu^4.
\end{align*}
For the four odd moments, dividing by $5\mu$ leaves the denominators
$30$, $1200$, $60\,000$ and $3\,600\,000$ in~\eqref{eq:odd}.
For example,~\eqref{eq:expand} gives
\[
 m_2=1-2\,\frac{14+12\mu^2}{30}
  +\frac{328+480\mu^2+24\mu^4}{1200}
 =\frac{17-20\mu^2+\mu^4}{50}.
\]
Each polynomial below decreases in $\mu^2$ on $[0,1]$ since its derivative
is linear or constant and negative at both endpoints. Substituting $100/157$
for $\mu^2$ gives the lower bounds and $7/11$ gives the upper bounds.
\begin{center}
\begin{tabular}{clc}
\toprule
$n$ & Exact value of $m_n$ & Rational bounds\\
\midrule
$1$ & $(8-6\mu^2)/15$ & $0.2785<m_1<0.2788$\\
$2$ & $(17-20\mu^2+\mu^4)/50$ & $0.0933<m_2<0.0936$\\
$3$ & $(300-427\mu^2+40\mu^4)/1250$ & $0.0354<m_3<0.0356$\\
$4$ & $(1695-2666\mu^2+348\mu^4)/9375$ & $0.0147<m_4<0.0149$\\
\bottomrule
\end{tabular}
\end{center}
The decimal endpoints are exact rationals. Substituting them in~\eqref{eq:five} gives
\begin{align*}
 R_5&>\tfrac{15}{8}\big[1+\tfrac34(0.2785^2+0.0933^2)
 +\tfrac{25}{32}\cdot0.0354^2+\tfrac{105}{128}\cdot0.0147^2\big]>1.9984,\\
 R_5&<\tfrac{15}{8}\big[1+\tfrac34(0.2788^2+0.0936^2)
 +\tfrac{25}{32}\cdot0.0356^2+\tfrac52\cdot0.0149^2\big]<1.9996 .
\end{align*}
Together with $R_1=1$ and Section~\ref{sec:small}, this proves
$R_k<2$ for every $k\le5$. Section~\ref{sec:lower} gives $R_k>2$
for every $k\ge6$. Thus six is the first dimension in which
Jonasson's upper bound fails. This completes the proof of
Theorem~\ref{thm:main}.\hfill$\square$

\clearpage

\section{Asymptotic consequences}\label{sec:asymptotic}
\subsection{The probability and the conditional strategies}
For $k\ge2$, let $\mathcal P_k$ denote the joint law of the optimal strategies given $E_k$.
We write $\TV$ for total variation distance.
Normalizing the measure in~\eqref{eq:exact} by $\Prob(E_k)$ gives
\begin{equation}\label{eq:ratio}
 \frac{d\mathcal P_k}{dQ_k}(p,q)=
 \frac{k}{L_k R_k}c(p)c(q)H_k\bigl((1-c(p)^2)(1-c(q)^2)\bigr).
\end{equation}

\begin{corollary}\label{cor:limits}
As $k\to\infty$,
\[
 R_k\sim\sqrt{\frac{\pi k}{2(\pi-1)}} .
\]
The conditional law of the strategies satisfies
\[
 \lim_{k\to\infty}\TV(\mathcal P_k,Q_k)=0 .
\]
\end{corollary}

\begin{proof}
For each $k$, construct $p$ and $q$ by applying~\eqref{eq:draw} to the first
$k$ terms of two independent sequences of i.i.d.\ half-normal variables.
The strong law of large numbers gives
\[
 c(p)=\frac{k^{-1}\sum_{i=1}^k G_i}{\sqrt{k^{-1}\sum_{i=1}^k G_i^2}}
 \longrightarrow\sqrt{2/\pi}\quad\text{almost surely}.
\]
The same holds for $c(q)$. To bound the integrand uniformly, note that
\[
 1-(1-c(p)^2)(1-c(q)^2)\ge\max\{c(p)^2,c(q)^2\}\ge1/k.
\]
For $0\le t\le1-1/k$ we have $t/(1-t)\le k-1$, so
$H_k(t)\le 2/\sqrt{1-t}$ by~\eqref{eq:Hform}. It follows that
\[
 0\le c(p)c(q)H_k\bigl((1-c(p)^2)(1-c(q)^2)\bigr)\le2 .
\]
Bounded convergence therefore gives
\begin{equation}\label{eq:limit}
 \frac{L_kR_k}{k}\longrightarrow
 \frac{2/\pi}{\sqrt{1-(1-2/\pi)^2}}=\frac1{\sqrt{\pi-1}} .
\end{equation}
Stirling's formula gives $L_k\sim\sqrt{2k/\pi}$, proving the first
claim. The integrand in~\eqref{eq:exact} converges in $L^1$ to the
same constant as its mean in~\eqref{eq:limit}. By~\eqref{eq:ratio},
\[
 \TV(\mathcal P_k,Q_k)
 =\frac12\E_{Q_k}\left|\frac{d\mathcal P_k}{dQ_k}-1\right|
 \longrightarrow0 .\qedhere
\]
\end{proof}

\clearpage
\subsection{The value conditional on full support}\label{sec:value}
In the orthonormal bases chosen in Section~\ref{sec:joint},
\[
 kv=\alpha-\sqrt{(1-c(p)^2)(1-c(q)^2)}\,B_{11} .
\]
Indeed, in these coordinates $x\trans Dy=\|x\|\|y\|D_{11}$ and
$D_{11}=c(p)c(q)B_{11}$. The variable $\alpha$ is a standard normal
independent of all the other entries.

To retain the scaled value in the integral~\eqref{eq:H}, multiply its
integrand by the Gaussian density of $\alpha$ at $s+\sqrt t\,w$.
Here $s$ is the argument of the density of $kv$, and $t$ is the
argument of $H_k$ in~\eqref{eq:exact}. Completing the square gives
\[
 (1-t)w^2+(s+\sqrt t\,w)^2=(w+\sqrt t\,s)^2+(1-t)s^2.
\]
The second moment of a normal variable with mean $-\sqrt t\,s$ and
variance one is $1+ts^2$. Integrating over $w$ therefore gives
\[
 \int_{\R}\left(1+\frac{w^2-1}{k-1}\right)
 \frac{e^{-[(1-t)w^2+(s+\sqrt t\,w)^2]/2}}{2\pi}\,dw
 =\left(1+\frac{ts^2}{k-1}\right)\frac{e^{-(1-t)s^2/2}}{\sqrt{2\pi}} .
\]
For positive strategies $p,q$, normalizing by $H_k(t)$ from~\eqref{eq:Hform}
gives the conditional density
\begin{equation}\label{eq:value-density}
 f_{kv\mid p,q}(s)=
 \frac{1+\frac{s^2}{k-1}(1-c(p)^2)(1-c(q)^2)}
 {\sqrt{2\pi}\,H_k\bigl((1-c(p)^2)(1-c(q)^2)\bigr)}
 e^{-\frac12s^2[1-(1-c(p)^2)(1-c(q)^2)]}.
\end{equation}
Together with~\eqref{eq:ratio} this specifies the joint law of both
strategies and the scaled game value given $E_k$.

\begin{corollary}\label{cor:value}
As $k\to\infty$,
\[
 kv\mid E_k\ \Rightarrow\ N\!\left(0,\frac{\pi^2}{4(\pi-1)}\right).
\]
\end{corollary}
\begin{proof}
Under the coupling used in Corollary~\ref{cor:limits},
$(1-c(p)^2)(1-c(q)^2)\to(1-2/\pi)^2$ almost surely. Thus for each $s$ the conditional
density in~\eqref{eq:value-density} converges to the centered normal
density of variance
\[
 \frac{1}{1-(1-2/\pi)^2}=\frac{\pi^2}{4(\pi-1)} .
\]
The densities converge in $L^1$ as well. Indeed, their pointwise
minimum with the limiting density is bounded by that density and
converges to it. Its integral tends to one, so the integral of the
absolute difference tends to zero.

For any bounded continuous test function, the conditional expectations
therefore converge almost surely under this coupling. They are bounded by the
supremum norm of the test function, so bounded convergence gives the
same limit after averaging over $Q_k$. Replacing $Q_k$ by $\mathcal P_k$
changes the average by at most twice this norm times
$\TV(\mathcal P_k,Q_k)$, which tends to zero.
\end{proof}

Without conditioning on full support, Zhou \cite{zhou} obtains a limiting variance of $\pi^2/4$ for $kv$.

\clearpage
\section{Related work}\label{sec:related}
Roberts \cite{kernel,roberts} computed the full-support probability for
Cauchy payoffs. Manley \cite[Chs.~3, 4 and~9]{manley} studied Gaussian
subgames and uniform games of order three, and Brandl \cite{brandl}
determined support probabilities for a class of skew-symmetric games.
For Gaussian games, Jonasson \cite{jonasson}, Cosson and Massouli\'e
\cite{cosson}, and Zhou \cite{zhou} studied typical support sizes and
game values. Faris and Maier \cite[Theorem~2 and Table~1]{faris} proved
$\Prob(E_k)\le2^{1-k}$. In $100{,}000$ Gaussian games of order six
they reported a full-support frequency of $0.0022$,
above the bound $2/4^5=0.001953125$ later conjectured by Jonasson.
Atashbar's counting formula \cite[\S5.2]{atashbar} also yields~\eqref{eq:exact},
from which the asymptotic formula for $R_k$ in Corollary~\ref{cor:limits}
follows by bounded convergence and Stirling's formula.
This asymptotic implies that Jonasson's upper bound fails in all
sufficiently large dimensions. Theorem~\ref{thm:main} strengthens this
conclusion by establishing the lower bound in every dimension and
showing that the upper bound holds exactly when $k\le5$.

\appendix
\section{The next term and the rate of convergence}\label{sec:appendix}
We refine the probability estimate in Corollary~\ref{cor:limits} to
\begin{equation}\label{eq:second}
 R_k=\sqrt{\frac{\pi k}{2(\pi-1)}}
 \left[1+\frac{-\pi^3+5\pi^2-10}{8(\pi-1)^2k}+o(k^{-1})\right].
\end{equation}
For the conditional strategies we obtain
\begin{equation}\label{eq:TV}
 \lim_{k\to\infty}\sqrt k\,\TV(\mathcal P_k,Q_k)
 =\frac{\sqrt{\pi(\pi-3)}}{2\sqrt2\,(\pi-1)}.
\end{equation}
We realize $(p,q)\sim Q_k$ using the two independent half-normal sequences of Corollary~\ref{cor:limits}.

\subsection{Moments of the cosine}
Recall that $\mu=\sqrt{2/\pi}$. Applying Stirling's formula
to~\eqref{eq:mean} gives
\[
 \E c(p)=\frac{L_k}{\sqrt k}=\mu\left(1+\frac1{4k}+O(k^{-2})\right).
\]
The identity $S_k=\sqrt{k}\|G\|c(p)$ and independence give
\[
 \E[c(p)^2]=\frac{\E[S_k^2]}{k\,\E\|G\|^2}
 =\frac{1+(k-1)\mu^2}{k}.
\]
Combining these two moments gives
\begin{equation}\label{eq:variance}
 k\,\E[(c(p)-\mu)^2]=1-\frac32\mu^2+O(k^{-1})
 =1-\frac3\pi+O(k^{-1}).
\end{equation}

Let $\overline G$ and $\overline{G^2}$ denote the sample means
of $G_i$ and $G_i^2$. Since $\overline G=c(p)\sqrt{\overline{G^2}}$
and $0\le c(p)\le1$,
\[
 |c(p)-\mu|\le|\overline G-\mu|+|1-\sqrt{\overline{G^2}}|
 \le|\overline G-\mu|+|1-\overline{G^2}|.
\]
Both centered sample means have fourth moments of order $k^{-2}$.
Indeed, for independent copies of a centered variable $X$ the fourth
moment of their sum is $k\E[X^4]+3k(k-1)(\E[X^2])^2$.
It follows that $\E|c(p)-\mu|^4=O(k^{-2})$ and
$\E|c(p)-\mu|^3=O(k^{-3/2})$. The same estimates hold for $c(q)$.
By Markov's inequality the probability that $(c(p),c(q))$ lies outside
any fixed neighborhood of $(\mu,\mu)$ is $O(k^{-2})$.

\subsection{Expanding the probability}
As a function of the two cosines, the first term of the integrand
in~\eqref{eq:exact} is
\[
 f(a,b)=\frac{ab}{\sqrt{a^2+b^2-a^2b^2}}.
\]
Its first two derivatives in the first coordinate are
\begin{align*}
 f_a(a,b)&=\frac{b^3}{(a^2+b^2-a^2b^2)^{3/2}},\\
 f_{aa}(a,b)&=-\frac{3a(1-b^2)b^3}{(a^2+b^2-a^2b^2)^{5/2}} .
\end{align*}
At $(\mu,\mu)$ the function equals $1/\sqrt{\pi-1}$, and
\begin{equation}\label{eq:derivatives}
 \begin{aligned}
 \frac{f_a(\mu,\mu)}{f(\mu,\mu)}&=\frac{1}{\mu(2-\mu^2)},\\
 \frac{f_{aa}(\mu,\mu)}{f(\mu,\mu)}&=-\frac{3(1-\mu^2)}{\mu^2(2-\mu^2)^2}.
 \end{aligned}
\end{equation}

By symmetry the derivatives in the second coordinate have the same
values. By independence the expected mixed term is
$f_{ab}(\mu,\mu)(\E c(p)-\mu)^2=O(k^{-2})$.
Taylor's formula and~\eqref{eq:variance} give
\[
 \E[f(c(p),c(q))]=f(\mu,\mu)+
 \frac{\frac{\mu}{2}f_a(\mu,\mu)+(1-3/\pi)f_{aa}(\mu,\mu)}{k}
 +o(k^{-1}).
\]
The third derivatives are bounded near $(\mu,\mu)$, so the expected
absolute remainder there is $O(k^{-3/2})$. Outside that neighborhood
the integrand and the Taylor polynomial are bounded, giving a
contribution of order $k^{-2}$.

The estimates in the proof of Corollary~\ref{cor:limits} bound the second
term of the integrand in~\eqref{eq:exact} by one. After multiplication by
$k$, the contribution from outside the neighborhood is $O(k^{-1})$.
Inside, the scaled term is bounded and converges almost surely. Hence
\[
 k\,\E\!\left[
 \frac{c(p)c(q)(1-c(p)^2)(1-c(q)^2)}
 {(k-1)[1-(1-c(p)^2)(1-c(q)^2)]^{3/2}}\right]
 \longrightarrow f(\mu,\mu)\frac{(1-\mu^2)^2}{\mu^2(2-\mu^2)} .
\]
The factor $k/L_k$ contributes a relative correction of $-1/(4k)$.
Using~\eqref{eq:derivatives} and $\mu^2=2/\pi$, the total coefficient
of $1/k$ is
\[
 -\frac14+\frac{\pi}{4(\pi-1)}
 -\frac{3\pi(\pi-2)(\pi-3)}{8(\pi-1)^2}
 +\frac{(\pi-2)^2}{4(\pi-1)}
 =\frac{-\pi^3+5\pi^2-10}{8(\pi-1)^2}.
\]
This proves~\eqref{eq:second}.

\clearpage
\subsection{Total variation}
Expanding $c(p)=\overline G/\sqrt{\overline{G^2}}$ to first order at
$(\mu,1)$ gives
\[
 \sqrt k(c(p)-\mu)=\frac1{\sqrt k}\sum_{i=1}^k
 \left[G_i-\mu-\frac{\mu}{2}(G_i^2-1)\right]+o_{\Prob}(1).
\]
The error tends to zero in probability since the two sample means
fluctuate on the scale $k^{-1/2}$. The summands have mean zero.
Using $\E[G_i^3]=2\mu$ and $\E[G_i^4]=3$, their variance is
\[
 (1-\mu^2)+\frac{\mu^2}{4}\cdot2-\mu(2\mu-\mu)=1-\frac3\pi .
\]
The central limit theorem and independence give
\[
 \sqrt k(c(p)+c(q)-2\mu)\ \Rightarrow\ N\!\left(0,\,2(1-3/\pi)\right).
\]
By~\eqref{eq:variance}, the second moments on the left are bounded.
Uniform integrability then gives convergence of the first absolute
moments to $2\sqrt{1-3/\pi}/\sqrt\pi$.

The first-order Taylor remainder of $f$ has expected absolute value
$O(k^{-1})$ by~\eqref{eq:variance} and the fourth-moment estimate.
The second term in the integrand has the same bound, and
$L_kR_k/k=f(\mu,\mu)+O(k^{-1})$ by~\eqref{eq:second}. Thus~\eqref{eq:ratio}
gives
\[
 \E\left|\frac{d\mathcal P_k}{dQ_k}-1-
 \frac{c(p)+c(q)-2\mu}{\mu(2-\mu^2)}\right|=O(k^{-1}).
\]
Taking half the expected absolute difference of the densities yields
\[
 \lim_{k\to\infty}\sqrt k\,\TV(\mathcal P_k,Q_k)
 =\frac{\sqrt{1-3/\pi}}{\sqrt\pi\,\mu(2-\mu^2)}
 =\frac{\sqrt{\pi(\pi-3)}}{2\sqrt2\,(\pi-1)} .
\]
This proves~\eqref{eq:TV}.

\end{document}